\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,booktabs,array}
\usepackage{xcolor,hyperref}
\definecolor{labblue}{HTML}{214761}
\definecolor{labteal}{HTML}{2D6F73}
\hypersetup{colorlinks=true,linkcolor=labblue,citecolor=labteal,urlcolor=labteal,pdftitle={The Sharp Four-Tick Mandelstam-Tamm Limit on a Periodic C19 Lattice},pdfauthor={Greg D. Partin}}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\title{\bfseries The Sharp Four-Tick Mandelstam--Tamm Limit on a Periodic C19 Lattice\\[0.4em]
\large A source-linked Lean 4 formalization of frequency variance and native overlap}
\author{Greg D. Partin\\\small Emergent Physics Lab, Los Angeles, California, USA\\
\small \href{https://orcid.org/0009-0004-0327-6528}{ORCID 0009-0004-0327-6528}}
\date{December 28, 2026 \quad Version 1.0}
\begin{document}
\maketitle
\begin{abstract}
We formalize a sharp integer-tick orthogonalization limit for
positive-frequency free transverse tangent packets of a reciprocal two-field
C19 lattice. Differentiation of the centered native update about an axial
uniform equilibrium gives the transverse recurrence, and periodic Fourier
Parseval identifies the normalized spectral overlap with the lattice-averaged
matter overlap. Under the strict full-band stability condition
$h>0$, $425h^2<4$, no normalized packet reaches zero overlap through tick
three. An equal-weight spectral-edge pair on a period-four torus attains
zero overlap at tick four at an analytically selected interior stable
step, saturating the Mandelstam--Tamm frequency-variance bound. The proof
establishes the angle inequality at every tick, a survival-amplitude
bound in its first-quadrant range, and a fixed-step two-mode resonance
criterion. A separate exact finite-amplitude reciprocal history admits
a first zero at tick 128 at its own selected step, with the regulator
field evolving under the native update. Four ticks is a minimum over
admissible steps in the specified free sector, not a universal
physical time limit or an arbitrary nonlinear Hamiltonian theorem.
Exact owner source and accepted LeanPool port are linked.
\end{abstract}
\noindent\textbf{Keywords:} Lean 4; formal verification; C19 lattice;
Mandelstam--Tamm; orthogonalization; discrete dynamics; periodic Fourier analysis.
\section{Question and claim boundary}
The conventional Mandelstam--Tamm speed limit \cite{mt,deffner}
relates the angle between a state and its evolved state to the
dispersion of its generator. Conventionally, orthogonalization time
is expressed using energy uncertainty and $\hbar$. Here the question is
whether an analogous inequality and a sharp first integer step arise
from a specific native lattice update without importing a continuum-time
phase law. The result is a derivation and saturation certificate for this
discrete model, not a new discovery of the classical inequality. A related
Lean formalization for a tight-binding energy-current inequality is
credited in \cite{physlib}; its theorem has a different statement and model.
\section{Native recurrence and periodic spectrum}
At each cubic-lattice site $i$, two fields $\Psi_i,\chi_i\in\C^3$ evolve
from successive complete layers. The stencil has six face neighbors
of weight 2 and twelve edge neighbors of weight 1, plus the center,
which cancels in differences. Define
\[
(L f)_i=\sum_v w_v(f_i-f_{i+v}),\quad
W_i=\chi_i\times\Psi_i,\quad G_i=(LW)_i,\quad H_i=(L\chi)_i .
\]
The shared action uses $\chi_0=19$, equal kinetic weights, and the
same reciprocal force terms as C19Core \cite{core}. Writing
$\rho_\Psi=|\Psi|^2$, $\rho_\chi=|\chi|^2$, its native
accelerations in the directed-bond convention are
\begin{align*}
 A_{\Psi,i}&=-(\rho_{\Psi,i}+\rho_{\chi,i})\Psi_i
  -\frac{2}{19^2}G_i\times\overline{\chi_i},\\
 A_{\chi,i}&=-\left[\rho_{\Psi,i}
  +\frac{3(\rho_{\chi,i}-361)^5}{19^8}\right]\chi_i
  -\frac{2}{19^2}\overline{\Psi_i}\times G_i-2H_i .
\end{align*}
The exact step for either field $q$ is
$q_{n+2}=2q_{n+1}-q_n+h^2 A(q_{n+1})$.
The proof differentiates the simultaneous update at
$\Psi=0,\chi=(19,0,0)$ along transverse matter data on both committed
layers. The two transverse matter components satisfy
\[
 u_{n+2}=(2-h^2(361+2L))u_{n+1}-u_n.
\]
All first derivatives of the regulator field vanish there because
the prepared perturbation contributes to that row at quadratic order.
The inactive matter component stays zero in the exact launch step.
These facts are checked by \texttt{transverse\_native\_step} and associated
update lemmas.
For cubic period $N>0$, Fourier synthesis on the torus separates the
transverse components. The squared rate for momentum $k$ is
$K(k)=361+\lambda(k)$, where
\[
\lambda(k)=48-8(x+y+z+xy+xz+yz),\quad
(x,y,z)=(\cos k_1,\cos k_2,\cos k_3).
\]
Lean checks $0\leq\lambda\leq64$ directly from the stencil. Both bounds
are attained for $N=4$: the uniform mode and edge checkerboard
$k=(\pi,\pi,0)$. The free rate band is $[361,425]$.
The full-band condition $425 h^2<4$ ensures unit roots strictly
away from the double-root stability endpoint.
\section{Exact phase and the variance bound}
For a rate $K$ and positive step $h$, the positive-imaginary unit root
of the centered recurrence has angle and frequency
\[
 \theta_h(K)=\arccos(1-h^2K/2),\qquad
 \omega_h(K)=\theta_h(K)/h.
\]
This is the actual characteristic root, not a continuous-time
approximation $e^{\ii h\sqrt K}$. Let $a_j\in\C$ be finite modal
amplitudes, including the transverse component label, and set
$p_j=|a_j|^2$, $\sum_j p_j=1$. At tick $n$, Parseval gives
\[
 C(n)=\frac{1}{N^3}\sum_{i,s}\overline{u_{0,s}(i)}u_{n,s}(i)
     =\sum_j p_j e^{\ii n\theta_h(K_j)} .
\]
Define the mean frequency and variance by
\[
 \bar\omega=\sum_j p_j\omega_h(K_j),\qquad
 \sigma_\omega^2=\sum_j p_j(\omega_h(K_j)-\bar\omega)^2.
\]
For elapsed coordinate time $t=nh$, Lean proves
$\arccos|C(n)|\leq t\sigma_\omega$.
The finite-mode proof uses a quadratic lower support for cosine on
the first-quadrant angular parameter and the centered frequency
distribution. If $t\sigma_\omega\leq\pi/2$, it implies
$|C(n)|\geq\cos(t\sigma_\omega)$. Thus a zero overlap requires
$t\sigma_\omega\geq\pi/2$. This is a frequency-variance certificate for
the selected branch; identifying it with a nonlinear energy variance
is outside scope.
\section{The sharp four-tick statement}
Let $\theta_-=\theta_h(361)$ and $\theta_+=\theta_h(425)$.
The strict stability interval implies
$\theta_+-\theta_-<\pi/3$. For $n\leq3$, rotate all mode phases by
the negative midpoint $-n(\theta_-+\theta_+)/2$. Every rotated phase
then satisfies
\[
 |n(\theta_h(K_j)-(\theta_-+\theta_+)/2)|<\pi/2 .
\]
All contributing cosine terms are strictly positive. The nonnegative
weights sum to one, so the complex sum has positive real part after
that common rotation. It cannot be zero.
As $h\downarrow0$ the spectral-edge gap tends to zero, while at the
upper limit $h=2/\sqrt{425}$ it exceeds $\pi/4$. The endpoint is used
only for bracketing. Continuity gives a positive step strictly inside
the stability region where $\theta_+-\theta_-=\pi/4$.
Equal amplitudes on the uniform and checkerboard modes on the period-four
grid in separate transverse components yield
$C(n)=\tfrac12(e^{\ii n\theta_-}+e^{\ii n\theta_+})$.
At $n=4$ the phases differ by exactly $\pi$, so $C(4)=0$.
Their standard deviation is $\sigma_\omega=(\theta_+-\theta_-)/(2h)$,
hence $4h\sigma_\omega=\pi/2$. The lower bound excludes earlier ticks,
making four the sharp minimum in tick count over the permitted step
sizes in this free sector.
\section{Resonance and a distinct nonlinear witness}
At a fixed step, two modal weights $p,1-p$, with $0\leq p\leq1$,
yield
\[
 |C(n)|^2=(2p-1)^2+2p(1-p)(1+\cos(n\Delta\theta)).
\]
The survival amplitude is at least $|2p-1|$, and zero is equivalent
to $p=1/2$ and $n\Delta\theta=(2m+1)\pi$ for some integer $m$.
For a reduced nonnegative rational gap ratio
$\Delta\theta/\pi=a/b$, $b>0$, eligible ticks are $n=bq$
with $qa$ odd. If $a$ is odd, the first is $b$. A prescribed stable
step need not satisfy this resonance condition.
An independent exact finite-amplitude witness occupies two matter
components with intensity $1/2$ each on a period-four lattice, using
the uniform and axis-wave profiles. Its squared matter rates are 362
and 386 and the regulator squared rate is $373/361$. The full coupled
centered action advances both fields at every layer, retaining the
regulator phase. At a separately selected $h\in(0,1/18)$ the matter
overlap vanishes for the first time at tick 128 with equality in its
own modal frequency-variance bound. The free axis-wave witness uses
rates 361 and 385 and also first saturates at tick 128 at its own step.
Neither witness is a minimization over steps for the nonlinear system.
\section{Machine-checked scope and reproduction}
\begingroup\small
\begin{tabular}{@{}p{0.57\linewidth}p{0.36\linewidth}@{}}
\toprule
Declaration in \texttt{C19SpeedLimit} & Role \\
\midrule
\texttt{transverse\_native\_step} & Exact native derivative \\
\texttt{packet\_native\_overlap} & Periodic Parseval readout \\
\texttt{native\_packet\_angle} & Angle inequality \\
\texttt{no\_native\_orthogonality\_before\_four} & Sharp lower bound \\
\texttt{four\_tick\_native\_witness} & Attained stable equality \\
\texttt{fixed\_tick\_pair\_zero\_iff} & Two-mode zero criterion \\
\texttt{occupied\_first\_saturating\_tick} & Exact occupied orbit \\
\bottomrule
\end{tabular}\endgroup
\par
The exact owner source is
\href{https://github.com/gpartin/LeanQuantumSpeedLimitDerivation/tree/b1d48f215dc5f649bb2c41dc993bbb6c33948c09}{b1d48f215dc5f649bb2c41dc993bbb6c33948c09},
with C19Core pinned at
\href{https://github.com/gpartin/C19Core/tree/c4cc12f3c6b4e99cc7c6a2ce7bc9d0134d7729b7}{c4cc12f3c6b4e99cc7c6a2ce7bc9d0134d7729b7}.
Run \texttt{lake exe cache get} and \texttt{python verify.py} from
the pinned owner source in a compatible environment.
The verified downstream port is
\href{https://github.com/LeanPool/lean-pool/pull/1736}{LeanPool PR \#1736},
merged as
\href{https://github.com/LeanPool/lean-pool/tree/354079e0995d4aee528b0df0e7598dcd9c2ecc71/LeanPool/C19QuantumSpeedLimit}{354079e0995d4aee528b0df0e7598dcd9c2ecc71}.
No numerical simulation is needed for the formal statements.
\par
\textbf{Limitations.} No universal speed bound for arbitrary
initial data, nonperiodic packets, interacting or nonlinear matter,
laboratory detection frequencies, operational clock calibration,
physical energy variance or empirical validity is claimed. Four ticks
does not specify an SI time scale and requires the stated stability
and positive-frequency preparation.
\par
\textbf{Availability, disclosure and license.} The owner Lean source
retains MIT. This manuscript is CC BY-NC-ND 4.0. Research and proof
direction are by Greg D. Partin. AI-assisted drafting and formalization
used ChatGPT/Codex; exact model versions were not recorded. Lean
verification establishes model consequences, not physical validation.


\begin{thebibliography}{9}
\bibitem{mt} L. Mandelstam and I. Tamm, The uncertainty relation between
energy and time in non-relativistic quantum mechanics, J. Phys. (USSR)
9 (1945), 249--254.
\bibitem{deffner} S. Deffner and S. Campbell,
Quantum speed limits: from Heisenberg's uncertainty principle to optimal
quantum control, J. Phys. A 50 (2017), 453001.
\href{https://doi.org/10.1088/1751-8121/aa86c6}{doi:10.1088/1751-8121/aa86c6}.
\bibitem{physlib} E. Nava-Hernandez, Physlib Lean formalization,
\href{https://github.com/leanprover-community/physlib/blob/f79323bc21514ec27a5cb6aaebcf93b1109a7286/PhyslibAlpha/CondensedMatter/TightBindingChain/Current/MandelstamTamm.lean}{Mandelstam--Tamm tight-binding chain development}, pinned source.
\bibitem{core} G. D. Partin, C19Core: Variational Dynamics,
Conservation, and Controlled Long-Wave Approximation for a Reciprocal
Two-Field Lattice, v1.1 (2026).
\href{https://doi.org/10.5281/zenodo.25694933}{doi:10.5281/zenodo.25694933}.
\end{thebibliography}
\end{document}